\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Five Pairing Terms for Four Ternary Factors},pdfauthor={Zhonghan Wang},pdfsubject={Preprint}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\title{Five Pairing Terms for Four Ternary Factors}
\author{\href{https://orcid.org/0009-0005-0318-3804}{Zhonghan Wang}\\\small Independent Researcher}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A pairing term in a four-way array factors across one of the three balanced cuts. We determine the generic minimum number of terms for arrays of format $3\times3\times3\times3$ over any algebraically closed field. Five suffice, and the multiplicities of the cuts must be $2,2,1$ in some order. A unimodular Jacobian minor proves dominance in every characteristic. Independently, a rational contraction certificate proves exact representability over $\C$ for the tensor of the ternary length-four MDS code and a neighborhood of it. The minimum for that particular tensor remains open here.
\end{abstract}

\section{Two distinct questions}
Let $K$ be a field. We consider entries indexed by $a,b,c,d\in\{0,1,2\}$. A term is a product of two arbitrary $3\times 3$ matrices on disjoint pairs of indices. One may change the pairing from term to term. Denote the minimum length of a sum of such products by $p(T)$. This definition excludes singleton cuts. For example, the format studied below is
\begin{equation}\label{map}
\Phi(U,V)_{abcd}=
\sum_{i=1}^2 U_i(a,b)V_i(c,d)+
\sum_{i=3}^4 U_i(a,c)V_i(b,d)+U_5(a,d)V_5(b,c).
\end{equation}
Our first question concerns the generic value of $p$. Our second concerns the particular complex tensor
\[
 T_{abcd}=\mathbf{1}\{c=a+b,\ d=a-b\pmod 3\}.
\]
The modular arithmetic refers to the labels. Each pair of coordinates determines the other two because the four defining linear forms on $\mathbb F_3^2$ are pairwise independent. Hence each balanced flattening is a permutation matrix of rank nine. Nine terms are necessary if only one cut is used.

The asymptotic resource question of \cite{wang} imposes a restriction on the number of branches across tensor powers. Here we count the summands for one copy. In particular, expanding a five-term decomposition independently on each copy gives $5^n$ branches on $n$ copies. This does not achieve a subexponential branch budget.

\begin{theorem}\label{generic}
Over any algebraically closed field, on a nonempty Zariski open subset of $K^{81}$ one has $p=5$. Every minimal expression there has cut counts $(2,2,1)$ up to permutation.
\end{theorem}
\begin{theorem}\label{special}
Every $T+E$ with $\max_{a,b,c,d}\max(|\Re E_{abcd}|,|\Im E_{abcd}|)\le 2^{-32}$ is in the complex image of \eqref{map}.
\end{theorem}

Theorem~\ref{generic} alone gives approximation over $\C$, since a nonempty Zariski open subset is Euclidean dense. It need not contain a specified point. Theorem~\ref{special} resolves that membership issue using a different witness.

\section{Generic length and the allocation of terms}
Group the terms by their cuts. A group of $r$ terms is a matrix of rank at most $r$ in its own flattening. For $0\le r\le5$ that locus has dimension $18r-r^2$. Indeed, on a chart with an invertible $r$ by $r$ minor, the pivot rows and columns determine all other entries by the vanishing Schur complement. Smaller ranks have smaller dimensions by the same calculation, with rank zero a point. There are finitely many charts.
The closure of the sum for counts $(r,s,t)$ thus has dimension at most
\[
18(r+s+t)-r^2-s^2-t^2.
\]
For at most four terms, even the bound $72$ suffices. With five terms the unordered possibilities are
\[
\begin{array}{c|ccccc}
(r,s,t)&(5,0,0)&(4,1,0)&(3,2,0)&(3,1,1)&(2,2,1)\\ \hline
\text{dimension bound}&65&73&77&79&81 .
\end{array}
\]
The proper closed sets from all excluded patterns and permutations form a finite union of dimension below 81.

For the remaining pattern flatten each factor in row-major order and concatenate in the order $U_1,V_1,\ldots,U_5,V_5$. Fix the nine zero-based coordinates
\[
 16,\ 26,\ 27,\ 34,\ 51,\ 59,\ 67,\ 69,\ 88
\]
at their values in the following table. Rows of this table encode the indicated binary digits as separate entries.
\begin{center}
\begin{tabular}{cccc}\toprule
$i$&cut&$U_i$&$V_i$\\\midrule
1&$ab|cd$&\texttt{001000001}&\texttt{000000010}\\
2&$ab|cd$&\texttt{000001100}&\texttt{100000000}\\
3&$ac|bd$&\texttt{100011000}&\texttt{000001100}\\
4&$ac|bd$&\texttt{010010000}&\texttt{101010000}\\
5&$ad|bc$&\texttt{100010101}&\texttt{010001110}\\\bottomrule
\end{tabular}
\end{center}
This defines a square polynomial map $P$. In lexicographic output order with the free coordinates in increasing order, the integer Jacobian at this point has determinant $+1$. The short certificate \texttt{checks/check.py} forms column $j$ by adding one to that variable and subtracting the original output. This is exact by separate linearity. Fraction-free elimination gives the determinant, and a second computation differentiates the products directly modulo two.

\begin{proof}[Proof of Theorem~\ref{generic}]
The Jacobian remains invertible over $K$. Translate the input and output so the point and its image are zero. A nonzero polynomial relation among the outputs would have a lowest nonzero homogeneous part which remains nonzero after composition with the invertible linear term. Hence the 81 outputs are algebraically independent, in every characteristic.

For clarity, each input coordinate is algebraic over the field of these outputs by transcendence degree. Clearing denominators and inverting the product $g$ of the nonzero leading coefficients gives a finite extension of rings
\[
 A=K[P,1/g(P)]\ \subset\ B=K[x,1/g(P)].
\]
For every $y$ with $g(y)\ne0$, evaluation defines a maximal ideal $\mathfrak m$ in $A$. The quotient $B/\mathfrak m B$ is nonzero. Otherwise a finite generating column of $B$ would equal itself multiplied on the left by a matrix with entries in $\mathfrak m$. The determinant of the identity minus that matrix would annihilate $1$ yet equal $1$ modulo $\mathfrak m$. A residue field of the quotient is a finite extension of $K$, hence $K$. It supplies a preimage of $y$. Thus the image contains the entire nonempty open set $g\ne0$, up to the translation. Removing the finite union of lower-dimensional closures above proves the claim.
\end{proof}

\section{An exact certificate near the code tensor}
Identify $\C^{90}$ and $\C^{81}$ with $\R^{180}$ and $\R^{162}$ by interleaving real and imaginary parts. Use the coordinate maximum norm and induced maximum absolute row sum. The center $A$ is specified by \texttt{checks/point.json}. Its ten rows follow the order above, each containing nine integer pairs with common denominator $S=2^{42}$ for conversion to the real coordinates. Thus each coordinate is an integer divided by $S$.

Let $J=D\Phi(A)$. The verifier \texttt{checks/exact.py} builds an approximate right inverse $W$ of size $180\times162$ with dyadic entries. It uses a rounded computation of $J^\mathsf{T}(JJ^\mathsf{T})^{-1}$ only to propose a witness. It then evaluates the following three inequalities by integer arithmetic with denominators cleared:
\begin{equation}\label{bounds}
\|\Phi(A)-T\|_\infty\le 2^{-32},\qquad
\|I-JW\|_\infty\le1/4,\qquad
\|W\|_\infty\le1024.
\end{equation}
For reproduction, the residual is stored multiplied by $S^2$ and the derivative by $S$. For each complex product $(x+iy)(s+it)$ one adds $xs-yt$ and $xt+ys$ to separate output coordinates. The two derivative rows are obtained by differentiating these expressions. The check uses the signed residual before any norm is taken. Altering a target coordinate by one or zeroing a column of $W$ causes rejection in separate negative controls.

\begin{proof}[Proof of Theorem~\ref{special}]
Put $\rho=2^{-30}$ and define on the closed ball of radius $\rho$ in $\R^{162}$
\[
 H(z)=z+T+E-\Phi(A+Wz)
     =T+E-\Phi(A)+(I-JW)z-\Phi(Wz).
\]
Each real output coordinate contains only ten signed products, two per complex term. Writing $\gamma=\|W\|_\infty$, the quadratic term has norm at most $10\gamma^2\rho^2$. Subtracting two products by changing one factor at a time gives Lipschitz constant at most $20\gamma^2\rho$. Consequently \eqref{bounds} yields
\[
 \frac{\|H(z)\|_\infty}{\rho}\le \frac34+\frac{10}{1024}<1,\qquad
 \operatorname{Lip}(H)\le\frac14+\frac{20}{1024}<1.
\]
Completeness gives a fixed point $z_*$, so $\Phi(A+Wz_*)=T+E$. Iterating $H$ from zero specifies exact factors within $2^{-20}$ of the given center. Uniqueness here concerns this correction in the ball only.
\end{proof}

\begin{corollary}
Every absolutely maximally entangled pure state of four qutrits admits a decomposition of length at most five across the three pairings.
\end{corollary}
\begin{proof}
The normalized tensor $T/3$ has every two-party reduced density matrix equal to $I_9/9$ by the permutation property. By \cite[Theorem 1]{rather} all such states are equivalent under local unitaries. Each of the four single-site maps acts on one factor of each product, preserving its pairing. A scalar may be absorbed into one factor per term.
\end{proof}

The generic lower bound does not decide whether $p(T)$ is five. In particular, although the flattening rank of $T$ is nine at each cut, a term from a different cut can itself have rank nine there.

\section*{Contributions and use of AI}
Zhonghan Wang directed the research, set the objectives and verification criteria, reviewed and checked the arguments and results, and takes responsibility for the paper. Generative AI contributed substantially to the mathematical derivations, literature checks, implementation, verification and drafting. A separate model family examined selected anonymized arguments. The external model did not execute the certificates.

\end{document}